\documentclass[11pt,reqno]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amssymb,mathtools}
\usepackage{booktabs,tikz}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\pv}{p.v.}

\title[Planar fractional perimeter]{Minimal cones and interior regularity for planar fractional perimeter}
\author{Roy van Rijn}
\date{}
\hypersetup{
  pdftitle={Minimal cones and interior regularity for planar fractional perimeter},
  pdfauthor={Roy van Rijn}
}

\pdftrailerid{}
\begin{document}
\begin{abstract}
For every $0<s<1$, the nonconstant locally minimizing cones for the
equal-weight fractional perimeter in the plane are two complementary
half-planes and the $120^\circ$ triple junction. This answers a conjecture
of Cesaroni and Novaga. The cone proof excludes repeated phases by
estimating both faces of a sector together. We also prove full interior
regularity for finite planar minimizing partitions. The interface is
smooth except at isolated triple points, where exactly three
$C^{1,\alpha}$ arcs meet at $120^\circ$ and the labelled tangent is
unique. The junction proof splits the spherical data of the weighted
extension into a homogeneous part controlled by angular concavity and a
zero-trace remainder that can be damped radially. The resulting
extension energy excess decays as $O(r^s)$.
\end{abstract}
\maketitle

\section{Introduction}

How many phases can meet at the vertex of a minimizing planar
fractional perimeter cone, and at which angles? Cesaroni and Novaga
proved that for orders sufficiently close to one the only nonconstant
minimizing cones are the half-plane partition and the $120^\circ$
triple junction \cite[Theorem~3.4]{CN}. They conjectured the same
classification for every order $s\in(0,1)$ \cite[Remark~3.5]{CN}. We
prove this classification for the entire range.

Write $U$ for a measurable labelling of $\R^2$ by a finite set and
$E_i=\{U=i\}$ for its phases. We identify labellings up to null sets
and allow empty phases. For a ball $B$, the equal-weight fractional
perimeter is the ordered cut
\begin{equation}\label{eq:cut}
 P_s(U;B)=
 \iint_{(p,q)\notin B^c\times B^c}
 K_s(p-q)\one_{\{U(p)\ne U(q)\}}\,dp\,dq,\qquad
 K_s(z)=|z|^{-2-s}.
\end{equation}
This is the sum of the phase perimeters in \cite[(1)--(2)]{CN}.
Local minimality in an open set $\Omega$ means minimality of
\eqref{eq:cut} in every ball compactly contained in $\Omega$ among
labellings agreeing with $U$ outside the ball, with no volume
constraints. For global local minimality we take $\Omega=\R^2$. A cone is a labelling invariant under dilations about
a vertex, which we take to be the origin.

\begin{theorem}\label{thm:classification}
For each $0<s<1$, a nonconstant planar cone with finitely many labels
locally minimizes the equal-weight fractional perimeter if and only if,
up to rigid motion and relabelling, its nonempty phases are two
complementary half-planes or three sectors of opening $120^\circ$.
\end{theorem}

For each phase let $E_i^\circ$ denote the open set of points of
$\Omega$ with a neighbourhood on which $U=i$ almost everywhere.
The interior interface is the union of their relative boundaries
in $\Omega$.

\begin{theorem}\label{thm:regularity}
Let $0<s<1$ and let $U$ be a locally minimizing finite labelling in an
open set $\Omega\subset\R^2$. The open phase representatives
$E_i^\circ$ agree with the phases in $\Omega$ up to null sets. The
interior interface is locally a smooth embedded curve except at a
relatively closed, locally finite set of points. Near each exceptional
point exactly three phases occur and the interface consists of three
embedded $C^{1,\alpha}$ arcs, smooth away from their common endpoint.
Their tangent rays make angles of $120^\circ$, and the labelled tangent
partition is unique. The exponent $\alpha>0$ can be chosen to depend
only on $s$.
\end{theorem}

A phase can occupy several sectors in the definition of a cone. The
pattern $A,B,A,C$ illustrates why this matters. If we retreat one
$A$ sector and transfer the exposed region to its neighbours, the
other $A$ sector still attracts the retreating phase. An estimate on
one moving face alone must account for this interaction. We compare
both faces with those of a reference partition in which only the two
neighbouring labels fill the exterior. In the example, the other
$A$ sector contributes twice to the discrepancy seen from the nearer
face and once from the farther face on each side of the bisector.
Adding the two face variations produces a combination of angular
kernel values that is largest at the original faces. Stationarity
fixes its value there. The retreat increases the distance from the
old vertex, so homogeneity then gives a strict gain. This comparison
uses only the label at each exterior direction and applies to any
number of repeated sectors.

Gabard and Millot's partial regularity theorem gives the finite-sector
reduction for minimizing cones with at least three phases
\cite[Theorems~1.4 and 5.24]{GM}. The two-phase classification is due
to Savin and Valdinoci \cite[Theorem~1]{SV}. We prove tripod minimality
by fiber rearrangement and reflection.

Cesaroni and Novaga proved smoothness off a discrete singular set
for planar Dirichlet-minimizing clusters \cite[Theorem~2.6]{CN}.
Theorem~\ref{thm:regularity} describes the interface at those singular
points. The cone classification and the compactness theory of
\cite{GM} force every singular blow-up to be a tripod.
Compactness gives three separate arms on each small annulus, but
the tangent tripod could a priori depend on the sequence of radii.
We control the orientation by comparing fillings of a hemisphere.
For the three labels along its equator, the homogeneous extension
has energy at most that of the regular tripod. This is a concavity
inequality for the energy of the three angular intervals. The
remaining spherical data vanish on the equator and can be damped
radially, improving the energy by a fixed fraction. The resulting
decay controls the motion of the extensions across scales and gives
H\"older continuity of the tangent of each arm up to the junction.
Epiperimetric estimates also yield junction regularity for local
harmonic maps into trees and spectral partitions
\cite[Theorems~1.3, 1.6 and 1.7]{OV}, where the tangent maps have degree $3/2$.
Here the filling uses degree-zero extensions and the simplex constraint
on the flat trace.

\section{Sector reduction and stationarity}

A minimizing labelling has finite perimeter in every ball. Indeed,
a comparison that fills the ball with one label has cut at most twice
the fractional perimeter of that ball. For two nonempty phases
\eqref{eq:cut} is twice the set perimeter, with the same competitors
as in \cite[(1)]{SV}. Theorem~1 of \cite{SV} gives a half-plane.

For $m\ge3$ nonempty phases we use \cite[Theorem~1.4 and
Corollary~5.6]{GM} in the ball $B_2$ about the origin. Their order
is $s/2$, and the coefficients $\sigma_{ij}=1$ for $i\ne j$ and
$\sigma_{ii}=0$ are the squared distances between vertices of a
regular simplex. Thus $\sigma\in\mathcal S_m^2$ and the tension
ratio is $1<(m-1)/(m-2)$. The three integrals in their definition
\cite[(1.19)--(1.20)]{GM} give half of \eqref{eq:cut}, by splitting
the ordered pairs according to which points are in the ball and
including their overall factor $1/2$. Our finite-cut labelling is
therefore in their class $\mathcal A_m(B_2)$ and satisfies their
minimality condition (1.26).

In dimension two their exceptional stratum is countable
\cite[Theorem~5.24]{GM}, and the interface is smooth elsewhere.
Take the open representatives, consisting of points with a
neighbourhood on which the phase is full almost everywhere. These
agree locally with the phases up to null sets. Their boundaries and
the property of being smooth near an interface point are invariant
under dilations. Any nonsmooth point on the unit circle would
generate a segment of nonsmooth points within $B_2$, contradicting countability.
The smooth interface is transverse to the unit circle because its
tangent direction is radial. Thus the closed intersection with the
circle is discrete and finite. Each sector between successive
interface rays has constant label, with different labels across
each ray.

At any point $p$ on an interface ray other than the vertex, with
labels $i,j$ on its two sides, minimality implies
\begin{equation}\label{eq:stationarity}
 \pv\int_{\R^2} K_s(p-q)(\one_{E_j}(q)-\one_{E_i}(q))\,dq=0.
\end{equation}
To see this, choose a disk around $p$ meeting only that ray and use
flows with compact support in a smaller disk. For the smooth kernel
$(|z|^2+\varepsilon^2)^{-1-s/2}$ the first variation is twice the
integral of the potential in \eqref{eq:stationarity} against the outward
normal velocity of $E_i$. This follows by the divergence theorem in
the two moving variables. In the pulled-back cut the derivative is
dominated by a constant times the original cut integrand on pairs
touching the disk. In fact the velocity difference is bounded by a
constant times the separation, the flow is uniformly bi-Lipschitz
for small times, and the smoothed kernel satisfies
$|z||\nabla K_\varepsilon(z)|\le (2+s)K_s(z)$. This justifies
differentiation and passage to the singular kernel. On the ray the
local half-disks cancel for every radial truncation. The remaining
integrals converge locally uniformly on the region of variation.
Arbitrary normal velocities of either sign give
\eqref{eq:stationarity}.

\section{The gain on the two moving faces}

Suppose there are at least four sectors, or three sectors of unequal
angles. A narrowest sector $S$ then has opening $2a<2\pi/3$. Rotate
it to
\[
 S=\{g>0\},\qquad g(x,y)=x-|y|\cot a.
\]
Let $A$ be its label and $B_+,B_-$ the labels of its upper and lower
neighbours. Both differ from $A$ and may coincide with each other.
Set $e_1=(1,0)$ and $v_\pm=(\cos a,\pm\sin a)$. For $t\ge0$ put
$S_t=S+te_1$. Define $U_t$ by leaving $U$ unchanged outside $S$,
keeping $A$ on $S_t$, and giving $S\setminus S_t$ the label $B_+$ for
$y>0$ and $B_-$ for $y<0$. These labellings provide potentials on the
two moving faces. The bounded competitor will be defined in
Section~\ref{sec:taper}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.1cm,y=1.1cm, every node/.style={font=\small}]
  \coordinate (O) at (0,0);
  \coordinate (T) at (1.25,0);
  \coordinate (P) at (3.15,0.95);
  \coordinate (Q) at (3.15,-0.95);
  \draw[densely dashed,gray] (O)--(4.05,2.025) (O)--(4.05,-2.025);
  \draw[thick] (4.05,1.4)--(T)--(4.05,-1.4);
  \draw[gray] (-0.12,0)--(2.6,0);
  \draw[gray,thin] (O)--(P) (O)--(Q);
  \fill (O) circle (1.35pt) node[below left] {$0$};
  \fill (T) circle (1.35pt) node[below] {$te_1$};
  \fill (P) circle (1.35pt) node[above right] {$p_+$};
  \fill (Q) circle (1.35pt) node[below right] {$p_-$};
  \node[anchor=west] at (3.55,0) {$S_t$};
\end{tikzpicture}
\caption{The original faces of $S$ are dashed. The retreat moves the
vertex to $te_1$ and the two evaluation points lie at the same
distance from that vertex.}
\label{fig:retreat}
\end{figure}

For $r>0$ let $p_\pm=te_1+r v_\pm$ as in
Figure~\ref{fig:retreat}, and define
\[
 d_\pm(t,r)=\pv\int_{\R^2} K_s(p_\pm-q)
   \big(\one_{\{U_t(q)=B_\pm\}}-\one_{\{U_t(q)=A\}}\big)\,dq .
\]
By \eqref{eq:stationarity}, $d_\pm(0,r)=0$.

\begin{samepage}
Use as a reference $V_t$ the labelling that has $A$ on $S_t$ and
$B_\pm$ everywhere else according to the sign of $y$. This is a
translate of $V_0$. Its potential at either face is $H r^{-s}$
for some $H>0$. Reflection in the upper face through $p_+$ maps
$S_t$ to the sector of angles $(a,3a)$ about $te_1$. Since
$3a<\pi$, this sector lies strictly inside the region with label
$B_+$, including when both neighbours have that label. After
reflection cancels the two sector integrals, the residual region
stays away from $p_+$. Its potential is finite and positive, and
homogeneity gives the factor $r^{-s}$.

\end{samepage}

The labellings $U_t$ and $V_t$ agree in the old sector and their
difference in $S^c$ depends only on direction about the origin.
Write $p_\pm=R(\cos\theta,\pm\sin\theta)$, so that
\[
 R=(r^2+t^2+2rt\cos a)^{1/2},\qquad 0\le\theta\le a.
\]
Let $D(\theta)$ be the sum of the two integrals over $S^c$ of the
reference minus actual potential integrands, with the kernel evaluated
at the unit vectors of arguments $\pm\theta$. The integrand difference
vanishes near the evaluation directions where they meet $S^c$.
Homogeneity and stationarity at $t=0$ give
\begin{equation}\label{eq:discrepancy}
 d_+(t,r)+d_-(t,r)=2H r^{-s}-R^{-s}D(\theta),
 \qquad D(a)=2H .
\end{equation}

\begin{lemma}\label{lem:convex}
The angular kernel
\[
 k(u)=\int_0^\infty
       \frac{\rho\,d\rho}{(1+\rho^2-2\rho\cos u)^{1+s/2}},
 \qquad 0<u<2\pi,
\]
is symmetric about $\pi$, strictly decreasing on $(0,\pi)$, and
strictly convex on $(0,2\pi)$.
\end{lemma}

\begin{proof}
Symmetry and monotonicity follow from the integrand. On
$[\pi/2,\pi]$ its second derivative is the sum of nonnegative terms
proportional to $-\cos u$ and $\sin^2u$, with positive sum. For
$0<u<\pi/2$ substitute $\rho-\cos u=\sin u\cot v$. This yields
\[
 k(u)=\frac{1}{s}+f(u)I(u),\qquad
 f(u)=\cos u\,\sin^{-1-s}u,\qquad
 I(u)=\int_u^\pi\sin^s v\,dv .
\]
Here $f''>0$, from differentiating
$f'=-\sin^{-s}u-(1+s)\cos^2u\,\sin^{-2-s}u$, and
$2f'I'+fI''=2+(2+s)\cot^2 u>0$. Thus $k''=f''I+2f'I'+fI''>0$.
Differentiation under the radial integral is justified locally
away from $0,2\pi$, where the denominators are bounded away from
zero for bounded $\rho$ and the differentiated tails are integrable.
Symmetry completes the proof.
\end{proof}

Consider an exterior direction of angle $\phi\in(a,\pi)$.
The kernel values at the upper and lower evaluation points are
$N=k(\phi-\theta)$ and $F=k(\phi+\theta)$. The contribution to
$D(\theta)$ per unit angle is given in Table~\ref{tab:discrepancy}.
For example, with distinct neighbours and actual label $A$, the
upper indicator difference changes from $1$ in the reference to
$-1$ in the actual labelling. The lower difference changes from
$0$ to $-1$. This gives $2N+F$. The table for the lower exterior
is obtained by interchanging the signs and taking $\phi$ to be
the absolute angle. The discrepancy vanishes on the neighbouring
arcs next to both original faces, so its support stays at positive
angular distance from the evaluation directions.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}lcc@{}}
 \toprule
 Actual label on the upper exterior & Distinct neighbours & Coincident neighbours \\
 \midrule
 $B_+$ & $0$ & $0$ \\
 $B_-$ with $B_-\ne B_+$ & $N-F$ & \textemdash \\
 $A$ & $2N+F$ & $2(N+F)$ \\
 Another label & $N$ & $N+F$ \\
 \bottomrule
\end{tabular}
\caption{Contributions to the sum of the two exterior discrepancies.
The near and far angular interactions are $N$ and $F$, respectively.}
\label{tab:discrepancy}
\end{table}

Every entry is nondecreasing as $\theta$ increases from $0$ to $a$.
For $N$ this is monotonicity of $k$ on $(0,\pi)$. For $N+F$ it
follows from $k'(\phi+\theta)-k'(\phi-\theta)\ge0$. For $N-F$,
the derivative is
\[
 -k'(\phi-\theta)-k'(\phi+\theta)
 = k'(2\pi-\phi-\theta)-k'(\phi-\theta)\ge0,
\]
using symmetry, convexity, and $\phi\le\pi$. The term $2N+F$
is the sum of $N$ and $N+F$. Integrating gives $D(\theta)\le D(a)$.
Since $R>r$ for $t>0$, \eqref{eq:discrepancy} yields
\begin{equation}\label{eq:gain}
 d_+(t,r)+d_-(t,r)\ge 2H(r^{-s}-R^{-s})>0
 \qquad(t,r>0).
\end{equation}

\section{A bounded competitor}\label{sec:taper}

For a bounded measurable set $L\subset S$, relabel just $L$ by
$b(p)=B_{\sgn y_p}$. Denote the result by $U^L$ and put
$\chi(p,q)=\one_{\{b(p)\ne b(q)\}}$ inside $S$. For $p\in S$
off the axis put $t=g(p)$, $r=|y_p|/\sin a$, and write
$d(p)=d_\pm(t,r)$ according to the sign of $y_p$. Let
\[
 I_L=\{(p,q)\in(S\setminus L)\times L:g(p)<g(q)\}.
\]
In a ball containing $L$, the exact cut difference is
\begin{equation}\label{eq:energy}
 P_s(U^L;B)-P_s(U;B)
 =-2\int_L d(p)\,dp+
   4\iint_{I_L} K_s(p-q)(1-\chi(p,q)/2)\,dp\,dq.
\end{equation}

First impose the truncation $|p-q|>\varepsilon$ in every integral.
For $p\in L$, pairs with a single changed point contribute twice
the kernel interaction of $p$ with
$\one_{S\setminus L}+\one_{E_A\setminus S}-\one_{E_{b(p)}}$.
The potential $d(p)$ has positive set $E_{b(p)}$ together with the
lower levels of $S$ with replacement label $b(p)$. Its negative set
is $E_A\setminus S$ together with the higher levels of $S$. Adding
$2\int_Ld$ cancels both exterior terms, including every other
sector labelled $A$. For a pair of points in $S$ at different levels, only membership
in $L$ matters. If only the higher point changes, the coefficient
is $2$ from the cut and $2(1-\chi)$ from the potential. If only
the lower point changes, the terms are $2$ and $-2$. If both change,
the terms are $2\chi$ and $2(1-\chi)-2$. If neither changes,
there is no contribution. Only the first case survives, giving
the term over $I_L$. Equal levels form a product-null set, which
proves the truncated identity.

Reflection bounds the truncated reference potential by $Hr^{-s}$.
The exterior discrepancy on each face is bounded in absolute value
by $C R^{-s}$ uniformly in the truncation. This uses the positive
angular separation of its support from the two evaluation
directions. The coordinates $t,r$ have Jacobian $\sin a$ on
each side of the axis. Since $R\ge r$, a constant times $r^{-s}$
dominates the truncated potentials and is integrable on each bounded
$L$ for $s<1$. Dominated convergence for the
potential and monotone convergence for the two cuts and the
nonnegative remainder give \eqref{eq:energy}, allowing an
infinite competitor cut if the remainder is infinite.

For $\ell\ge2$ set $\eta(u)=\max\{0,\min\{1,2-u\}\}$ and take
\[
 L_\ell=\{p\in S:g(p)<\eta(|p|/\ell)\}\subset B_{2\ell}.
\]
The set is symmetric in $y$ and contains on each side the patch
$1/4<t,r<1/2$. By \eqref{eq:gain} and the common Jacobian,
$\int_{L_\ell}d\ge c(a,s)>0$ with a lower bound independent
of $\ell$.

It remains to bound the nonnegative remainder in \eqref{eq:energy}.
On $I_{L_\ell}$ we have $|p|>\ell$, $|q|<2\ell$ and
\begin{equation}\label{eq:taper}
 0<g(q)-g(p)\le |p-q|/\ell,\qquad
 0\le g(p)-\eta(|p|/\ell)\le |p-q|/\ell.
\end{equation}
Both points are in strips of bounded width because $0<g<1$.
For points on opposite sides of the axis,
$|p-q|\ge |y_p|=r_p\sin a$ with $r_p>\ell-1$.
The available $q$ have area $O(\ell)$, so integration in $t_p,r_p$
gives a bound $O_{a,s}\bigl(\ell\int_{\ell-1}^\infty
r_p^{-2-s}\,dr_p\bigr)=O_{a,s}(\ell^{-s})$.

On the same side, use orthonormal coordinates $(u,n)$ along and
normal to the ray, with $n=g\sin a$. Let
$\delta=|u_p-u_q|$. The first inequality of \eqref{eq:taper}
gives $\delta\le |p-q|\le2\delta$. At fixed $u_p$, the function
$g(p)-\eta(|p|/\ell)$ increases in $n_p$ at rate at least
$(\sin a)^{-1}-\ell^{-1}$. The second inequality bounds the
allowed length of $n_p$ by $C\min(1,\delta/\ell)$. For fixed
$p,u_q$ the first inequality bounds the allowed length of $n_q$
by the same quantity. The $u_q$ interval has length $O(\ell)$.
Thus the same-side contribution is bounded by
\[
 C\ell\int_0^\infty \delta^{-2-s}\min(1,\delta/\ell)^2\,d\delta
   =O_{a,s}(\ell^{-s}).
\]
Since $s>0$, the remainder tends to zero as $\ell$ increases.
Equation~\eqref{eq:energy} now gives a strict improvement for
a bounded competitor, contradicting minimality. With the
two-phase theorem this leaves only the listed cones.

\section{Minimality of the half-plane and the tripod}

It suffices first to work with ball indicator kernels and integrate
the resulting comparisons using the layer-cake representation of
$K_s$. For an integrable ball indicator kernel $K$, if two labellings
agree off a bounded set, the relative difference of their cuts
over all ordered pairs is absolutely convergent and equals the
difference in any ball containing the changes. Extra labels can
be merged into one of the reference labels, which does not increase the
cut. For the half-plane, the signed difference with sign given by
the order of the normal coordinates bounds the absolute difference
of the two binary indicators from below. It agrees with the cut
for the reference half-plane. After subtracting the reference the
integrated linear term vanishes by radial symmetry, as in the
scalar calibration of \cite{Pag}.

For a tripod $Y$ take its middle phase $M=\{g_*>0\}$, where
$g_*(x,y)=x-|y|/\sqrt3$. The other two phases occupy the remaining
parts of the upper and lower half-planes. On every vertical line,
replace the $M$ set of the competitor by a centered interval of
the same length, and place the other phases on the remaining
lower and upper half-lines. This preserves agreement off some
bounded set. Indeed the vertical lines that can change range over
a bounded horizontal interval, on which the original tripod
interval lengths and the lengths of the modifications are bounded.

To compare cuts between two lines, let $k_0(y-y')$ be the section
of the ball kernel. It is even and nonincreasing in $|y-y'|$.
The cut is half the sum of the integrals of the absolute differences
of the three label indicators. For the middle label, the two masses
are unchanged and the overlap term increases by the one-dimensional
Riesz rearrangement inequality \cite[(1.2)]{BH}. For the outer labels
write $a,b$ for their signed thresholds on the first line,
\[
 a=\int_{\R}(\one_{\{U=B_-\}}-\one_{\{y<0\}})\,dy,\qquad
 b=\int_{\R}(\one_{\{y>0\}}-\one_{\{U=B_+\}})\,dy .
\]
Then $m=b-a$ is the middle length. Use primes for the second
line. At offset $h=y-y'$ the integrals of the two absolute
differences are at least $|a-a'-h|$ and $|b-b'-h|$, by the
absolute values of their signed integrals. For
$G(c)=\int k_0(h)|c-h|\,dh$ the sum of these lower bounds is
\[
 G(a-a')+G(b-b')\ \ge\ 2G((m-m')/2)
\]
by evenness and convexity. The rearranged outer half-lines
attain the last expression. Thus the fiber-pair cut is
nonincreasing. Subtract the corresponding cut of $Y$ and
integrate over the line pairs, using absolute convergence of
the relative differences.

For the rearranged labelling let $u$ indicate the middle phase
and let $\chi$ indicate opposite signs of the two vertical
coordinates. The cut indicator is
\[
 (1-\chi/2)|u(p)-u(q)|+\chi\bigl(1-(u(p)+u(q))/2\bigr).
\]
Bound the absolute difference from below by
$\sgn(g_*(p)-g_*(q))(u(p)-u(q))$. This is exact for $Y$.
After subtracting $Y$ and symmetrizing, the coefficient of the
indicator change at $p$ is the kernel integral of
\[
 (2-\chi)\sgn(g_*(p)-g_*(q))-\chi.
\]
The expression equals $-2$ inside the translated middle sector
$\{g_*(q)>g_*(p)\}$, $+2$ on the exterior neighbour on the same
side of the axis as $p$, and zero on the other neighbour.
The first two regions are reflections across the face containing
$p$ because the sectors of this translated tripod all have
opening $120^\circ$. Their kernel integrals are equal.
This proves the comparison for each ball kernel. In a common
ball containing the changes, apply Tonelli to each nonnegative
localized cut in the layer-cake representation of $K_s$. Integrating
the ball-kernel inequalities gives the fractional comparison and
completes the proof of Theorem~\ref{thm:classification}.

\section{Three arcs on each small annulus}\label{sec:annuli}

For the proof of Theorem~\ref{thm:regularity}, encode the label $i$ by a vertex $b_i$ of a centered
regular simplex of side length one. The trace $u=\sum_i b_i\one_{E_i}$ has
fractional quadratic energy proportional to the equal-weight perimeter.
Use the Poisson extension $V$ of order $s/2$ on $\{z>0\}\subset\R^3$
with weight $z^a$, where $a=1-s$. We use the squared-gradient energy
without a normalizing constant. The convention for the fractional
partition in Gabard and Millot is half our ordered cut, at their order $s/2$.
The ratio of maximum to minimum off-diagonal tension is $1$. Their
hypotheses apply on every interior ball. A single phase has no interface.
If the label set has two elements, one may add an empty label before
applying results formulated for at least three. Merging this label into one
of the old ones does not increase the cut of any competitor.

By \cite[Corollary~5.6]{GM} the open phase representatives agree with the
phases almost everywhere. By \cite[Lemmas~5.11, 5.13 and 7.12]{GM} every vanishing sequence
of radii at an interior point has a subsequence whose extension blow-ups
converge strongly on bounded half-balls in the weighted $H^1$ norm to a
degree-zero extension. The traces converge locally in $L^1$ to a minimizer
in the unit disk. At each fixed positive height, local trace convergence,
uniform boundedness and the integrable Poisson tail give convergence of
the rescaled Poisson integrals. Hence each limiting extension is the
Poisson extension of its tangent trace. Homogeneity and scaling give
minimality under every bounded change by shrinking the support into the
unit disk. At an interface
point the limit is nonconstant by \cite[Remark~5.20]{GM}. If a tangent is a
two-half-plane partition, its Poisson extension is translation invariant
along the boundary line, so its spine has dimension one by \cite[Lemma~5.18]{GM}.
The point belongs to the regular set of \cite[(5.30)]{GM}, and the proof of \cite[Theorem~1.4]{GM}
makes its interface smooth. Thus at every
singular point all tangent traces are tripods by Theorem~\ref{thm:classification}.

Translate a singular point to the origin and use the fixed scaled annulus
$1/4<|x|<4$. Along any subsequence converging to a tripod, take a ball of
fixed small radius $d$ centered at a point of one of its rays in a compact
subannulus. Use the radius $d$ small enough that the concentric ball of
radius $4d$ meets just the two incident sectors. Their sizes and $d$ can
be chosen uniformly along the compact portions of the rays. The other
phases have masses tending to zero in the large ball. Non-infiltration
from \cite[Proposition~7.1]{GM} removes them in the ball of radius
$2d$. By \cite[Lemma~7.9]{GM}, for either remaining phase $E$ and every $F$
agreeing with $E$ outside the ball $D$ of radius $d$, the single-set
fractional perimeter satisfies
\[
 {\rm Per}_s(E;D)\le {\rm Per}_s(F;D)+\Lambda |E\mathbin{\triangle} F|,
 \qquad \Lambda=\int_{|y|>d}|y|^{-2-s}\,dy .
\]
Indeed, for equal tensions the forcing term in their comparison is
the potential of the union of the absent phases, which is bounded on
$D$ by $\Lambda$. This is the scalar comparison of
\cite[Definition~1.1]{DVV}. After scaling a concentric subball of
radius $\rho<d$ to unit radius, its constant is $\rho^s\Lambda$.

On the entire compact subannulus, strong extension convergence gives
Hausdorff convergence of the interfaces by \cite[Corollary~5.10]{GM}.
Thus in the rescaled subball the boundary lies in a slab of width
tending to zero about the limiting line. This supplies the unit-ball
slab condition in \cite[Theorem~1.4]{DVV} at fixed $\rho^s\Lambda$.
The estimates in the proof via \cite[Theorem~2.18]{DVV}
\cite[\S2.6, (2.79) and the ensuing normal estimate]{DVV} give uniform
$C^{1,\beta}$ control on smaller patches for any fixed $0<\beta<s$.
Here the single-graph conclusion can also be seen from those estimates.
For a slab of width tending to zero, the normals approach the normal of
the limiting line. Indeed, the uniform tangent-plane estimate, tested
at a fixed small separation along the limiting line using Hausdorff
convergence, bounds the tilt by a constant times that separation to
the power $\beta$, plus a term tending to zero. Two boundary points
on the same short vertical segment in a thinner cylinder would
violate the same estimate, since their separation is at most the slab
width. A boundary point exists on each such segment because the two
faces of the cylinder have different labels, as follows from $L^1$
convergence and the absence of boundary away from the slab. The resulting
graphs converge in $C^1$ by the uniform $C^{1,\beta}$ bounds. At a
point of one of these graphs the two incident phases have a half-plane
tangent, so the regular-set argument above gives smoothness there.

Cover the pieces of the three rays at radii in $[1/2,2]$ by finitely
many such patches, extending them slightly beyond those radii. Away
from the patches, interface convergence excludes any additional
boundary. Transversality to the circles and the graph description imply
that each circle of those radii meets the approximating interface in
exactly three points, one near each ray. Each arm is a graph in the
radial coordinate, with uniform $C^{1,\beta}$ bounds for its angle
function on the rescaled interval $[1/2,2]$. Between the intersection
points the three labels are those of the limiting tripod, in cyclic
order. If the annular conclusions failed at arbitrarily small scales,
extract a sequence at those scales and apply the above argument to
its tripod limit. Thus they hold on every sufficiently small annulus.
In particular, the circles about the original point all have
three consecutive single arcs of distinct labels. On overlapping
annuli each branch is identified by its pair of adjacent labels.
This gives a punctured neighbourhood with three smooth radial graphs
ending at the vertex and only three phases. It also isolates the
singular point. The regular part of the interface is relatively open
in the interface, which is relatively closed in $\Omega$. Hence the
singular set is relatively closed and locally finite in $\Omega$.

\section{The cone part of the spherical energy}\label{sec:angular}

Put $d=2-s=1+a$ and $S=S^2_+$. For a spherical map $f$ abbreviate
\[
 A(f)=\int_S\omega_3^a|\nabla_Sf|^2\,d\omega,\qquad
 M(f)=\int_S\omega_3^a |f|^2\,d\omega .
\]
Let $u_c$ be the degree-zero trace of a finite sector partition, and
$w$ the restriction of its Poisson extension to $S$. The extension is
degree zero by scaling of the Poisson kernel. The local energy is finite,
since sectors have finite fractional perimeter on bounded sets for
$s<1$. For example, the measure of points with a possible change of label
under a displacement of length $t$ is $O(t)$ in a fixed ball for $0<t<1$
by the strip estimate along the finitely many rays. Thus
$A(w)$ is finite and the normalized energy of the extension in a
half-ball equals $A(w)/d$. The extension equation shows that $w$ is
orthogonal in $A$ to every weighted $H^1(S)$ map of zero equatorial
trace. To see this, multiply such a test function by a smooth radial
cutoff supported in an annulus and use the extension equation with
zero flat trace. The radial part vanishes by homogeneity.

We also have an angular formula for $A(w)$. In the weak
Dirichlet-to-Neumann identity \cite[\S2.2]{GM} use a test extension
$\eta(|X|)w(X/|X|)$ for a smooth compact radial cutoff $\eta$ supported
away from zero. Its trace is $u_c(x)\eta(|x|)$. The weighted bulk pairing
is $A(w)\int_0^\infty\eta(r)r^{1-s}\,dr$. On the boundary the common
norm of the simplex vertices gives the identity
\[
 (u_c(x)-u_c(y))\cdot
 (\eta(|x|)u_c(x)-\eta(|y|)u_c(y))
 =\tfrac12(\eta(|x|)+\eta(|y|))|u_c(x)-u_c(y)|^2.
\]
The weak formula extends to this compactly supported Sobolev test by
the trace identity. The symmetric pairing is absolutely convergent,
by boundedness and the sector strip estimate. Radial integration
therefore gives
\[
 A(w)=c_s\int_0^{2\pi}\int_0^{2\pi}
         k(\varphi-\theta)|u_c(e^{i\theta})-u_c(e^{i\varphi})|^2
             \,d\varphi\,d\theta,
\]
with a positive constant $c_s$ and the $2\pi$-periodic kernel of
Lemma~\ref{lem:convex}. The kernel is even,
positive away from multiples of $2\pi$, and $O_s(|t|^{-1-s})$ at
zero. For the last bound split $\rho$ into $[1/2,2]$ and its
complement and use
$1+\rho^2-2\rho\cos t=(1-\rho)^2+2\rho(1-\cos t)$.

If the equatorial trace has three distinct labels on single intervals of
lengths $\ell_i$, the formula is $A(w)=c_s\sum_i J(\ell_i)$ with
\[
 J(\ell)=\int_0^\ell\int_\ell^{2\pi} k(y-x)\,dy\,dx .
\]
The function $J$ is concave. For the bounded continuous truncation
$k_N=\min(k,N)$, differentiation of the corresponding $J_N$
gives $J_N'(\ell)=\int_0^{2\pi-\ell}k_N(t)\,dt-\int_0^\ell k_N(t)\,dt$ and
$J_N''(\ell)=-2k_N(\ell)\le 0$ by symmetry. The $J_N$ converge
pointwise by monotone convergence and finiteness of $J$: at each
interval endpoint the near-diagonal crossing integral is integrable
because $s<1$. Jensen's inequality, since $\sum_i\ell_i=2\pi$, gives
\begin{equation}\label{eq:angular-bound}
A(w)\le A(w_Y),
\end{equation}
where $w_Y$ is the spherical extension of the $120^\circ$ tripod.
In particular the bound requires neither a choice of orientation
nor a smallness bound on the three openings.

\section{Radial filling and decay of the excess}\label{sec:decay}

For an angular map $h$ with zero equatorial trace, the sharp inequality
\begin{equation}\label{eq:sphere-gap}
A(h)\ge 2s M(h)
\end{equation}
follows from the positive function $t^s$ in the height coordinate
$t=\omega_3\in(0,1)$. In these coordinates the area element is
$dt\,d\theta$ and the coefficient of $|\partial_t h|^2$ in $A(h)$
is $p(t)=t^a(1-t^2)$. The function $w_0(t)=t^s$ satisfies
$-(p w_0')'=2s\,t^a w_0$. On a truncated interval, integration by parts
gives
\[
 \int p|h_t|^2-2s\int t^a|h|^2
 =\int p w_0^2 |(h/w_0)'|^2+
       [p(w_0'/w_0)|h|^2] .
\]
The upper endpoint term is nonnegative. At $t=\varepsilon$ the
zero trace and Cauchy--Schwarz give
$\varepsilon^{-s}|h(\varepsilon,\theta)|^2
 \le C\int_0^\varepsilon p|h_t|^2\,dt$ for $\varepsilon<1/2$.
The integrated lower endpoint term tends to zero. Passing to the
endpoints and adding the nonnegative angular derivative term proves \eqref{eq:sphere-gap}.
The function $t^s$ attains equality.

At a singular point define
\[
 \Theta(r)=r^{-d}\int_{B_r^+}z^a|\nabla V|^2\,dX,\qquad
 \Theta_Y=A(w_Y)/d,\qquad e(r)=\Theta(r)-\Theta_Y .
\]
By extension monotonicity \cite[Lemma~5.3]{GM} and the tripod blow-ups,
$\Theta(r)\downarrow\Theta_Y$ as $r\downarrow0$, so $e\ge0$. At almost
every sufficiently small $r$, the spherical restriction $v_r=V(r\,\cdot)$
lies in weighted $H^1(S)$ and its equatorial trace is the circular
restriction of $u$. This follows by slicing on annuli and continuity of
the weighted trace on spherical patches at the equator. Equivalently,
approximate $V$ by smooth maps in a fixed weighted annulus, then take
a subsequence converging in the angular weighted Sobolev norm and in
the flat trace norm for almost every radius. By Section~\ref{sec:annuli} this circular trace
has three intervals. Let $w$ be the spherical Poisson extension of the
degree-zero trace with those intervals, and set $h=v_r-w$. The cone
filling with boundary values $v_r$ has normalized energy
\[
 \Theta_{\rm cone}(r)=\frac{A(v_r)}d=\frac{A(w)+A(h)}d
\]
by orthogonality. Instead fill the half-ball by
\[
 W(\rho\omega)=w(\omega)+(\rho/r)^s h(\omega),
                 \qquad 0<\rho<r .
\]
This matches $V$ on the spherical face, has discrete trace on the
flat disk because $h$ has zero trace, and has finite weighted energy.
It can be glued to $V$ outside the half-ball by matching the trace
at $\rho=r$.

The local comparison for this extension follows from
minimality of the original partition. If $W=V+\Phi$ with $\Phi$ compactly
supported in the closed half-space and its flat trace change $f$ supported
in an interior comparison ball, expand the energy difference into
$2\int z^a\nabla V\cdot\nabla\Phi+\int z^a|\nabla\Phi|^2$.
By the Dirichlet-to-Neumann formula \cite[\S2.2]{GM}, the first term
is twice the fractional mixed pairing of $u$ and $f$ times the
extension normalization. The second is bounded below by the energy
of the Poisson extension of $f$, which equals its fractional
seminorm squared times that same normalization. The resulting lower
bound is the normalized difference of the two trace energies, since
the data agree off the support of $f$. It is nonnegative for a
simplex-valued competitor. The energy comparison holds in a half-ball
whose closed flat disk is contained in an interior comparison ball.

Compute the normalized energy of $W$ by integrating in the radial
variable. By \eqref{eq:sphere-gap}, and using $d+2s=2+s$, it is
\[
 \frac{A(w)}d+\frac{A(h)+s^2 M(h)}{d+2s}
 \ \le\ \frac{A(w)}d+\frac12 A(h).
\]
Subtract $\Theta_Y$ and use \eqref{eq:angular-bound}. Minimality of $V$ now gives the
epiperimetric inequality
\begin{equation}\label{eq:epiperimetric}
e(r)\le (1-s/2)(\Theta_{\rm cone}(r)-\Theta_Y).
\end{equation}
Indeed, the cone part $A(w)/d-\Theta_Y$ is nonpositive, and
$\tfrac12=(1-s/2)/d$.

Differentiating the ball energy at almost every $r$ gives
\[
 r\Theta'(r)=A(v_r)+r^2 M(\partial_r v_r)-d\Theta(r)
             \ \ge\ d(\Theta_{\rm cone}(r)-\Theta(r)).
\]
Combining this with \eqref{eq:epiperimetric} and using $d=2(1-s/2)$ yields
$r e'(r)\ge s e(r)$. Since $e$ is locally absolutely continuous on
the positive radius interval, it follows that $r^{-s}e(r)$ is
nondecreasing. In particular
\begin{equation}\label{eq:decay}
e(r)\le C r^s
\end{equation}
for all sufficiently small $r$. This uses both the discrete trace
constraint in the choice of $W$ and the equal weights in \eqref{eq:angular-bound}.

\section{The labelled tangent and the regularity of the arcs}\label{sec:tangent}

The extension monotonicity identity gives
\[
 \Theta(R)-\Theta(r)=2\int_r^R t\, M(\partial_t v_t)\,dt .
\]
For $R/2\le t\le R$, Cauchy--Schwarz gives
\[
 M(v_R-v_t)^{1/2}
 \le (\log 2)^{1/2}\Big(\int_{R/2}^R
                  \rho\, M(\partial_\rho v_\rho)\,d\rho\Big)^{1/2}
 \le C R^{s/2}
\]
by \eqref{eq:decay}. Summing these bounds on dyadic intervals
shows that $v_r$ converges in weighted spherical $L^2$ to a single
$w_*$, with $M(v_r-w_*)^{1/2}=O(r^{s/2})$. Any subsequential tangent
extension from Section~\ref{sec:annuli}
has spherical restriction $w_*$, by convergence on annuli. Therefore
$w_*$ is the extension of a unique labelled tripod trace $u_*$.

Here is a quantitative passage from the extension to the planar
interfaces. Set $Z_r(X)=V(rX)-w_*(X/|X|)$. Radial integration
of the spherical estimate gives
$\int_{B_4^+}z^a|Z_r|^2=O(r^s)$. Its weighted gradient energy
on $B_4^+$ is uniformly bounded by extension monotonicity and the
finite cone energy. For $0<\eta<1$, compare the trace at $z=0$
with the values at heights in $(\eta/2,\eta)$. Vertical
Cauchy--Schwarz and weighted averaging give
\[
 \int_{B_2} |Z_r(x,0)|^2\,dx
 \le C\eta^{-(1+a)}\int_{B_4^+}z^a|Z_r|^2\,dX
       +C\eta^{1-a}\int_{B_4^+}z^a|\partial_z Z_r|^2\,dX .
\]
Indeed, the vertical difference squared is bounded by
$(\int_0^\eta z^{-a}\,dz)\int_0^\eta z^a|\partial_z Z_r|^2\,dz$.
Taking $\eta=r^{s/2}$ bounds the left side by $C r^{s^2/2}$.
The squared distance between distinct simplex vertices is one, so
this is a bound on the area where the rescaled labelling disagrees
with its labelled tangent tripod.

Annular graph convergence from Section~\ref{sec:annuli} is now to this fixed tripod.
Write its three ray angles as $\theta_i^*$ and the angle of the
$i$th arc at radius $r$ as $\theta_i(r)$, using continuous angle
branches near $\theta_i^*$. On the scaled annulus the angular widths of
the three mislabelled strips on a circle are
$|\theta_i(rt)-\theta_i^*|$. Thus the functions
$f_{i,r}(t)=\theta_i(rt)-\theta_i^*$ have $L^1([1/2,2])$ norm
$O(r^{s^2/2})$ by the area estimate. Their $C^{1,\beta}$ norms
there are uniformly bounded. On a smaller interval containing
$1$, a uniform Lipschitz bound gives
$\|f\|_\infty\le C\|f\|_1^{1/2}$ for small $\|f\|_1$.
A difference quotient and the uniform $\beta$-H\"older bound on
$f'$ give $\|f'\|_\infty\le C\|f\|_\infty^{\beta/(1+\beta)}$
on a further slightly smaller interval. In particular with
$\lambda=s^2\beta/(4(1+\beta))>0$,
\begin{equation}\label{eq:angles}
|\theta_i(r)-\theta_i^*|+r|\theta_i'(r)|
                              \le C r^\lambda .
\end{equation}

Parametrize the arc by $\gamma_i(r)=r e^{i\theta_i(r)}$ and
$\gamma_i(0)=0$. Equation~\eqref{eq:angles} gives $\gamma_i'(0)=e^{i\theta_i^*}$
and $|\gamma_i'(r)-\gamma_i'(0)|\le C r^\lambda$. The derivatives
in normalized radius have uniform $\beta$-H\"older bounds on
rescaled annuli. For positive comparable radii $r,t$,
\[
 |\gamma_i'(r)-\gamma_i'(t)|
 \le C\min\{r^\lambda,(|r-t|/r)^\beta\},
 \qquad r/2\le t\le 2r .
\]
Interpolate the two terms with
$\alpha=\lambda\beta/(\lambda+\beta)$ to obtain a bound
$C|r-t|^\alpha$. For noncomparable radii the estimates relative
to the endpoint give the same conclusion directly. Choosing,
for instance, $\beta=s/2$ gives an exponent depending only
on $s$. These radial parametrizations have nonzero derivative
and are embedded. The endpoint directions are the three rays of the
labelled tangent partition, and hence form $120^\circ$ angles.
This proves Theorem~\ref{thm:regularity}.

\paragraph{AI assistance and review.}
ChatGPT (OpenAI) assisted with mathematical arguments, literature checks,
exposition, proof review and verification code.

\end{document}